\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}\usepackage{lmodern,microtype,amssymb,mathtools,enumitem,tikz,booktabs}
\usepackage[a4paper,margin=2.9cm]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={A two-generated simple group of spread one},pdfauthor={August Norman},pdfsubject={An answer to Question 3.3 of arXiv:2210.09635},pdfkeywords={simple groups, spread, generating pairs, amalgamated products, Lean}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\gen}[1]{\langle #1\rangle}\newcommand{\inv}{^{-1}}

\newcommand{\he}{\hat e}
\newcommand{\lean}[1]{\texttt{#1}}
\title{A two-generated simple group of spread one}
\author{August Norman}
\date{29 December 2026; revised 2 January 2027}
\begin{document}
\begin{abstract}
We construct an infinite simple group $G$ that is generated by two elements and has spread exactly one: every nontrivial element of $G$ belongs to a generating pair, but there are two nontrivial elements $a,b$ such that no $z\in G$ satisfies $\gen{a,z}=\gen{b,z}=G$. This answers a question of Harper. The group is an amalgamated product of two free groups of infinite rank. The construction, the proof and the text were generated by an AI model. The theorem has been formally verified in Lean~4 with Mathlib, by a proof that uses the same construction.
\end{abstract}
\maketitle

\section{Introduction}
Let $G$ be a group. We call $z\in G$ a \emph{mate} of $x\in G$ if $\gen{x,z}=G$. The \emph{spread} $s(G)$ is the largest $k$ such that any $k$ nontrivial elements of $G$ have a common mate (and $s(G)=\infty$ if there is no largest $k$). For finite groups, $s(G)\ge1$ implies $s(G)\ge2$ by Burness, Guralnick and Harper \cite{BGH}, so no finite group has spread one. Harper's survey \cite{Harper} asks what happens for infinite simple groups:

\begin{quote}\textbf{Question 3.3 of \cite{Harper}.} Does there exist a $2$-generated simple group $G$ with $s(G)=1$?\end{quote}

\begin{theorem}\label{main}
There is a $2$-generated simple group $G$ with $s(G)=1$. It has the form $A*_{U=V}B$, where $A$ and $B$ are free groups of countably infinite rank.
\end{theorem}

\subsection*{Relation to earlier work}
The neighbouring Question 3.2 of \cite{Harper}, whether a $2$-generated simple group can have spread $0$, was answered by Barbieri and Zozaya \cite{BZ}. They use amalgams of free groups of the kind introduced by Camm \cite{Camm}, and exclude mates with the help of results of Kapovich and Weidmann \cite{KW} on two-generated groups acting on trees. We owe to \cite{BZ} the idea to look for the answer to Question 3.3 among such amalgams, and to control mates through the structure of the amalgam. Our proof does not use a result of \cite{BZ}, \cite{Camm} or \cite{KW}. In particular, Lemma~\ref{mates}, which describes the mates of $a$, is close in content to the results of \cite{KW}, but we prove what we need directly from normal forms. The graphs in Section~\ref{sec:ext} are coset graphs with partially defined letters, in the spirit of Stallings' foldings \cite{Stallings}.

Our group is not the first group of spread one. Donoven and Harper asked in the Kourovka Notebook \cite[Problem 21.38]{Kourovka} whether such a group exists, and a solution was given in 2026 by Nilradical \cite{Nil}: in Thompson's group $F$, the subgroup of all $f$ with $f'(0^+)=f'(1^-)$ has spread one. That group is not simple, since it contains the derived subgroup $F'$ as a proper nontrivial normal subgroup.

We searched for an earlier answer to Question 3.3 on 29 December 2026 and found none.

\subsection*{Provenance and verification}
August Norman directed the project, chose which question to pursue, and released this paper. Anthropic's Claude (Opus 5.6) proposed the question, found the construction and the proof, wrote the Lean files, and wrote the text.

\emph{What was checked formally.} Lean 4.34.1 with Mathlib v4.34.1 accepts a complete proof of the statement ``there is a simple group, generated by two elements, of spread exactly one''. The formal proof has no gaps (no \lean{sorry}) and depends only on the three standard axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The statement and its definitions are in the short file \lean{Statement.lean}, which uses only Mathlib, so a reader who trusts Lean needs to read only that file. That the group is an amalgam of free groups is part of the formal proof, but not of the formal statement. The files, and instructions to compile them, are at \url{https://github.com/purritolover/spread-one-simple-group}.

This paper is a written account of the formal proof. It follows the same construction and the same steps, and Section~\ref{sec:lean} lists where each step is found in the files.

\emph{Audit by another AI model.} OpenAI's GPT-6.3 Astra audited the statement and the Lean files at August Norman's request. It wrote its own version of Question 3.3 in Lean, proved that it is equivalent to the statement above, and rechecked the compiled proof with Lean's kernel. The report and its Lean file are in the folder \lean{audit} of the same repository.

An earlier draft, kept in the history of the repository, used a different and longer construction with factors of rank two. That construction has not been formalized, and nothing here depends on it.

\subsection*{Idea of the proof}
Let $A$ and $B$ be free on letters $a_0,a_1,\dots$ and $b_0,b_1,\dots$. We build $U\cong V$ as a union of finitely generated subgroups. At each stage we add finitely many relations $u=v$, chosen so that one more element of the group obtains a mate. Two invariants, called (S) and (C) below, survive all stages and imply that $a=a_0$ and $b=b_0$ have no common mate. The group is perfect, and a perfect group in which every nontrivial element has a mate is simple. Since the factors have infinite rank, the new relations can use letters that did not occur before, and this makes it easy to control which coincidences they create. In the end all letters are generated by the first few, and so by every pair $g$, $h$ where $h$ is the mate that we constructed for $g$.

\section{Words and graphs}
Let $F$ be a free group on a countable set of letters. Products of words are read \emph{from right to left}, so that words act on the left. If $I$ is a set of letters, we write $F^{I}$ for the subgroup generated by the letters not in $I$, that is, the set of elements in whose reduced word no letter of $I$ occurs. For a single letter $f$ we write $F^f$. As a free factor, $F^{I}$ is malnormal:
\begin{equation}\label{maln}
1\ne w\in F^{I},\quad xwx\inv\in F^{I}\ \Longrightarrow\ x\in F^{I}.
\end{equation}

A \emph{folded graph} is a set of vertices on which every letter acts as a partially defined injective map. We draw an edge with label $i$ from $z$ to $z'$ if $i$ maps $z$ to $z'$. For $w\in F$ we write $w\colon z\to z'$ if the reduced word of $w$, read from right to left, leads from $z$ to $z'$. If $w\colon z\to z'$ and $w'\colon z'\to z''$, then $w'w\colon z\to z''$, since cancelling an inverse pair in the label of a path does not change its ends.

\begin{lemma}\label{core}
Let $\Gamma$ be a folded graph with a vertex $o$, and let $U\le F$ be a subgroup with $u\colon o\to o$ for all $u\in U$. Let $w_0\neq1$ be cyclically reduced and $y\in F$ with $y\inv w_0y\in U$. Then there are $q\in yU$ and a vertex $z$ with $q\colon o\to z$ and $w_0\colon z\to z$.
\end{lemma}
\begin{proof}
The cancellation between $y$ and powers of $w_0$ is bounded. So for large $N$ the product $w_0\cdot q$ with $q=w_0^{N}y$ is reduced, and so is $w_0\inv\cdot q'$ with $q'=w_0^{-N}y$. Hence $q'^{-1}\cdot w_0\cdot q$ is a reduced product. It equals $y\inv w_0^{2N+1}y\in U$, so it is the label of a closed path at $o$. This path starts with $q\colon o\to z$ followed by $w_0\colon z\to z'$. We have $q\in yU$ and $q\inv w_0q=y\inv w_0y\in U$. So the element $w_0q=q\,(q\inv w_0q)$ leads from $o$ to $z$, and also from $o$ to $z'$. Hence $z'=z$.
\end{proof}

\section{Extending a subgroup by new letters}\label{sec:ext}
Fix a set $I$ of letters, which we call \emph{new}. Letters not in $I$, and elements of $F^{I}$, are called \emph{old}. Let $U_0\le F^{I}$. We add to $U_0$ elements of two kinds:
\begin{itemize}
\item \emph{loops}: elements $g_k\inv i_kg_k$ with $i_k\in I$ and $g_k$ old;
\item \emph{arcs}: elements $x_j=d_j\inv f e_j f c_j$ with one fixed letter $f\in I$ and $c_j,d_j,e_j$ old.
\end{itemize}
Let $U'$ be the subgroup generated by $U_0$ and these elements. Let $\Gamma$ be the following graph. Its vertices are the cosets $gU_0$, $g\in F$, and the pairs $(j,g)$ with $j$ an arc and $g\in F$. The base vertex is $o=U_0$. Old letters act by left multiplication. New letters have only the edges
\[ i_k\colon g_kU_0\to g_kU_0,\qquad f\colon c_jU_0\to(j,1),\qquad f\colon (j,e_j)\to d_jU_0 .\]
\begin{figure}[ht]
\begin{tikzpicture}[scale=1,every node/.style={font=\small},dot/.style={circle,fill,inner sep=1.2pt},>=stealth]
\draw[rounded corners=9pt] (-.6,-.75) rectangle (7.2,.5);\node at (6.5,-.45) {$F/U_0$};
\node[dot,label=below:{$g_kU_0$}] (g) at (.4,0) {};
\node[dot,label=below:{$c_jU_0$}] (c) at (2.4,0) {};\node[dot,label=below:{$d_jU_0$}] (d) at (5.2,0) {};
\draw[->] (g) to[out=130,in=50,looseness=26] node[above]{$i_k$} (g);
\node[dot,label=left:{$(j,1)$}] (p) at (2.4,1.6) {};\node[dot,label=right:{$(j,e_j)$}] (q) at (5.2,1.6) {};
\draw[->] (c)--(p) node[midway,left]{$f$};\draw[->] (q)--(d) node[midway,right]{$f$};
\draw[->,dashed] (p)--(q) node[midway,above]{$e_j$ (old letters)};
\end{tikzpicture}
\caption{A loop and an arc.}\label{fig}
\end{figure}

We call the extension \emph{folded} if, for each new letter, its loops and arcs start at different cosets and end at different cosets. This means that $g_kU_0\ne g_{l}U_0$ for two loops with $i_k=i_l$, that the $c_jU_0$ are pairwise distinct and distinct from the $g_kU_0$ with $i_k=f$, and the same for the $d_jU_0$. Then $\Gamma$ is a folded graph. (Among the pairs there can be no conflict.)

Now let $U_0$ be the first projection of a subgroup $E_0\le F\times F$. Later the second factor will be another free group, but here we need not distinguish them. We say that a subgroup $E\leq F\times F$ is \emph{functional} if $(1,v)\in E$ implies $v=1$.

\begin{lemma}\label{basic}
Suppose that the extension is folded.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every $w\in U'$ satisfies $w\colon o\to o$.
\item There is a map $\pi$ from the vertices of $\Gamma$ to $F/U'$ with $\pi(gU_0)=gU'$, and $\pi(z')=w\,\pi(z)$ whenever $w\colon z\to z'$.
\item $U'\cap F^{I}=U_0$.
\item Let $E_0$ be functional, and let $E'$ be generated by $E_0$ and pairs $(x,v_x)$, one for each new element $x$, with arbitrary $v_x\in F$. Then $E'$ is functional.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) holds for $U_0$, whose elements are old, and for the new elements by construction.
(b) Put $\pi(j,g)=gfc_jU'$. For the edges this is checked directly, for example $fe_jfc_jU'=d_jx_jU'=d_jU'$.
(c) An old element $w$ maps $o$ to $wU_0$ only. If $w\in U'$, then $wU_0=U_0$ by (a).

(d) Let $\tilde\Gamma$ have the vertices $(g,h)E_0$ and $(j,g,h)$ with $g,h\in F$. Old letters $i$ act by left multiplication with $(i,1)$. For new letters and all $h\in F$ there are the edges
\[ (g_k,h)E_0\to(g_k,hv\inv)E_0,\qquad (c_j,h)E_0\to(j,1,h),\qquad (j,e_j,h)\to(d_j,hv\inv)E_0, \]
where $v$ is the partner of the respective new element. This graph is folded: if, say, $(c_i,h)E_0=(c_j,h')E_0$, then $c_i\inv c_j\in U_0$, so $i=j$, and then $h=h'$ since $E_0$ is functional. Left multiplication by $(1,h)$ is an automorphism of $\tilde\Gamma$. We claim that
\[ w\colon (1,1)E_0\to(1,v\inv)E_0\qquad\text{for all }(w,v)\in E'. \]
This is clear for elements of $E_0$ and for the new generators, and by means of the automorphisms it passes to products and inverses. For $w=1$ we get $(1,v)\in E_0$, so $v=1$.
\end{proof}

\begin{lemma}\label{GE2}
Suppose that the extension is folded. Let $1\ne w\in F^{I}$ and $x\in F$ with $x\inv wx\in U'$. Then there is $x_0\in xU'$ with $x_0\inv wx_0\in U_0$.
\end{lemma}
\begin{proof}
Write $w=cw_0c\inv$ with $w_0$ cyclically reduced and all letters of $w_0$ among those of $w$. Lemma~\ref{core} with $y=c\inv x$ gives $q\in c\inv xU'$ and $z$ with $q\colon o\to z$ and $w_0\colon z\to z$. The old element $w_0\neq1$ fixes no vertex $(j,g)$, so $z=gU_0$ with $g\inv w_0g\in U_0$. By Lemma~\ref{basic}(b), $gU'=\pi(z)=qU'=c\inv xU'$. So $x_0=cg$ has the required properties.
\end{proof}

\subsection{Rigid extensions}
A folded extension is called \emph{rigid} if all loops have $g_k=1$, the $e_j$ are pairwise distinct, and
\begin{equation}\label{rigid}
p\inv e_jr\notin U_0\quad\text{for all }j,\ \ p\in\{1\}\cup\{c_i\},\ r\in\{1\}\cup\{d_i\}.
\end{equation}
An extension by loops at $1$ with different letters, and without arcs, is rigid. We call it an \emph{extension by letters}.

\begin{lemma}\label{pair}
Suppose that the extension is rigid. Consider two paths in $\Gamma$ with the same reduced label $R\,l\,L$, where $l$ is a new letter or its inverse, starting at different vertices. Then either $R$ is old and one of the two paths ends at a vertex $(j,g)$, or $L$ is old and one of the two paths starts at a vertex $(j,g)$.
\end{lemma}
\begin{proof}
As $\Gamma$ is folded, the two paths are at different vertices at each time. In particular they do not both run through a loop at $o$ when they read $l$. So one of them, say the first, runs through one of the two edges of an arc $j$, and $l=f^{\pm1}$. Replacing the label by its inverse if necessary, we may assume that it enters the set of vertices $(j,\cdot)$. We show that $R$ is old. Then the first path stays in this set, and we are done. Suppose that there is another new letter, and that $v$ is the old word between $l$ and the first new letter $l'$ after it.

\emph{Case $l=f$.} The first path is at $(j,1)$ after $l$ and at $(j,v)$ before $l'$. The only edges with new labels at the vertices $(j,\cdot)$ are the end of $f$ at $(j,1)$ and the start of $f$ at $(j,e_j)$. The first would mean $v=1$, $l'=f\inv$, and the label would not be reduced. So $v=e_j$ and $l'=f$. The second path is after $l$ at one of $o$, $(i,1)$ with $i\ne j$, $d_iU_0$. So before $l'=f$ it is at $e_jU_0$, $(i,e_j)$ or $e_jd_iU_0$. The edges with label $f$ start at $o$, $c_mU_0$ and $(i,e_i)$. By \eqref{rigid} and $e_i\ne e_j$ none of these is possible.

\emph{Case $l=f\inv$.} The first path is at $(j,e_j)$ after $l$ and at $(j,ve_j)$ before $l'$. As before we get $v=e_j\inv$ and $l'=f\inv$. The second path is after $l$ at one of $o$, $c_iU_0$, $(i,e_i)$ with $i\neq j$, and before $l'$ at $e_j\inv U_0$, $e_j\inv c_iU_0$ or $(i,e_j\inv e_i)$. The edges with label $f$ end at $o$, $d_mU_0$ and $(i,1)$. Again none of these is possible.
\end{proof}

\begin{lemma}\label{GE1}
Suppose that the extension is rigid.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A cyclically reduced element that is not old fixes at most one vertex of $\Gamma$.
\item If $1\ne w\in U'$, $x\notin U'$ and $x\inv wx\in U'$, then $r\inv wr\in U_0$ for some $r\in U'$.
\item If $w\in U'$, $g\in F^{I}\setminus U_0$ and $g\inv wg\in U'$, then $w\in U_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $w_0$ fixes two vertices, apply Lemma~\ref{pair} to $w_0^3$, with $l$ a new letter in the middle factor. Neither $R$ nor $L$ is old, a contradiction.

(b) Write $w=cw_0c\inv$ as before. Lemma~\ref{core} with $y=c\inv$ and with $y=c\inv x$ gives two vertices $z,z'$ fixed by $w_0$, with $\pi(z)=c\inv U'$ and $\pi(z')=c\inv xU'$. They are different, since $x\notin U'$. By (a), $w_0$ is old. As in the proof of Lemma~\ref{GE2}, $z=gU_0$ with $g\inv w_0g\in U_0$ and $gU'=c\inv U'$. Take $r=cg$.

(c) The element $w$ labels closed paths at $o$ and at $gU_0\ne o$. If $w$ were not old, Lemma~\ref{pair} would give an end of one of these paths among the vertices $(j,\cdot)$. So $w$ is old, and $w\in U_0$ by Lemma~\ref{basic}(c).
\end{proof}

\subsection{Extensions that can be erased}
Let $\theta\colon F\to F$ be the homomorphism that maps all letters in $I$ to $1$ and fixes all others. A \emph{loop extension} is a folded extension without arcs. A \emph{square extension} is the extension by one arc with $c=d=e=1$ and without loops, that is, by the element $f^2$. Both satisfy
\begin{equation}\label{theta}
\theta(U')=U_0 .
\end{equation}
\begin{lemma}\label{D1}
Let $U'$ be a loop extension of $U_0$. If $1\ne w\in U'$, $x\notin U'$ and $x\inv wx\in U'$, then $\theta(x)\notin U_0$.
\end{lemma}
\begin{proof}
In $\Gamma$ all vertices are cosets of $U_0$ and all edges with new labels are loops. So $w\colon z\to z'$ implies $z'=\theta(w)z$. As in the proof of Lemma~\ref{GE1}(b) we get $q\in c\inv U'$ and $q'\in c\inv xU'$ and vertices $z=\theta(q)U_0$, $z'=\theta(q')U_0$ with $\pi(z)\ne\pi(z')$. We have $q\inv q'=(cq)\inv\, x\,(x\inv cq')$ with $cq,\,x\inv cq'\in U'$. By \eqref{theta}, $\theta(q)\inv\theta(q')\in U_0\theta(x)U_0$. As $z\ne z'$, this gives $\theta(x)\notin U_0$.
\end{proof}

\subsection{Two conditions on a subgroup}
Let $a$ be a letter. We consider the following conditions on a subgroup $U\le F$.
\begin{itemize}[leftmargin=3em]
\item[(P)] $x\inv a^nx\notin U$ for all $x\in F$ and $n\ne0$.
\item[(C)] $(a^mv)^k\notin U$ for all $v\in U$, $m\neq0$ and $k\ge1$.
\end{itemize}
Both pass to subgroups of $U$.
\begin{lemma}\label{PC}
Let $U'$ be a folded extension of $U_0$, and suppose that $a$ is old.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $U_0$ satisfies \textup{(P)}, so does $U'$.
\item If $U_0$ satisfies \textup{(P)} and \textup{(C)}, and the extension is rigid, or a loop extension, or a square extension, then $U'$ satisfies \textup{(C)}.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is Lemma~\ref{GE2} with $w=a^n$. In (b), suppose that $v\in U'$, $s=a^mv$ and $s^k\in U'$. For a loop or square extension, apply $\theta$: we get $\theta(v)\in U_0$ and $(a^m\theta(v))^k\in U_0$, a contradiction. Let the extension be rigid. By (a), $a^m\notin U'$, so $s\ne1$ and $s^k\ne1$. As $a^m=sv\inv$, we have $a^{-m}s^ka^m=vs^kv\inv\in U'$. By Lemma~\ref{GE1}(c) with $g=a^m$, we get $s^k\in U_0$. So $vs^kv\inv=a^{-m}s^ka^m$ is old, and by \eqref{maln} $v$ is old. Hence $v\in U_0$, which contradicts (C) for $U_0$.
\end{proof}

\section{Admissible states}
From now on $A$ is free on $a_0,a_1,a_2,\dots$ and $B$ is free on $b_0,b_1,b_2,\dots$. We put $a=a_0$ and $b=b_0$. Everything in Section~\ref{sec:ext} is applied to $A$ (the \emph{left} side) with the letter $a$ and to $B$ (the \emph{right} side) with the letter $b$.

\begin{definition}
A \emph{state} is a subgroup $E\le A\times B$ which is the graph of an isomorphism $U\to V$ between its projections $U\le A$ and $V\le B$. It is \emph{admissible} if $U$ and $V$ satisfy (P) and (C) and the following holds.
\begin{itemize}[leftmargin=3em]
\item[(S)] Let $(u,v)\in E$ with $v\ne1$, and let $v=s^k$ with $s\in B\setminus V$. If $x\in A$ and $x\inv ux\in U$, then $x\in U$. The same holds with the two sides exchanged.
\end{itemize}
\end{definition}
So if an element of $V$ has a root outside $V$, then its partner in $U$ is not conjugate into $U$ in any unexpected way. For a state $E$ let
\[ G_E=A*_{U=V}B \]
be the amalgamated product. We think of the elements $(u,v)$ of $E$ as relations $u=v$, and say that we \emph{add the relations} $u_i=v_i$ to $E$ if we pass to the subgroup generated by $E$ and the $(u_i,v_i)$. If $E\le E'$, then $G_{E'}$ is a quotient of $G_E$.

The state $E=1$ is admissible. The union of an increasing sequence of admissible states is admissible, since a violation of (P), (C) or (S) involves only finitely many memberships, and non-memberships in the union hold at every stage.

We need two criteria for (S). For subgroups $U\le U'$ of $A$ consider the following properties, and similarly for $B$.
\begin{itemize}[leftmargin=3em]
\item[(R1)] If $1\ne w\in U'$, $x\notin U'$ and $x\inv wx\in U'$, then $r\inv wr\in U$ for some $r\in U'$.
\item[(R2)] If $1\ne w\in U$ and $x\inv wx\in U'$, then $x_0\inv wx_0\in U$ for some $x_0\in xU'$.
\end{itemize}
By Lemmas~\ref{GE2} and~\ref{GE1}, folded extensions have (R2), and rigid extensions have (R1) and (R2).

\begin{lemma}\label{trans}
Let $U_0\le U\le U'$. If $U_0\le U'$ has \textup{(R1)} and \textup{(R2)}, and $U_0\le U$ has \textup{(R2)}, then $U\leq U'$ has \textup{(R1)} and \textup{(R2)}.
\end{lemma}
\begin{proof}
(R1) is clear. For (R2) let $1\neq w\in U$ and $x\inv wx\in U'$. If $x\in U'$, take $x_0=1$. Otherwise (R1) gives $r\in U'$ with $w_1=r\inv wr\in U_0$. Since $rw_1r\inv\in U$, (R2) for $U_0\le U$ gives $y\in r\inv U$ with $w_2=y\inv w_1y\in U_0$. Put $t=ry$. Then $w_2=t\inv wt$, and $t\inv x$ conjugates $w_2$ into $U'$. So (R2) for $U_0\le U'$ gives $x_1\in t\inv xU'$ with $x_1\inv w_2x_1\in U_0$. Take $x_0=tx_1$.
\end{proof}

\begin{proposition}\label{T1}
Let $E\le E'$ be states with projections $U\le U'$ and $V\le V'$. Suppose that $E$ is admissible, that $U'$ and $V'$ satisfy \textup{(P)} and \textup{(C)}, that $U\le U'$ has \textup{(R1)} and \textup{(R2)}, and that $V\le V'$ has \textup{(R2)}. Then $E'$ is admissible.
\end{proposition}
\begin{proof}
We have to show (S). Let $(u,v)\in E'$ with $u,v\ne1$.

Let $v=s^k$ with $s\in B\setminus V'$ and $x\inv ux\in U'$, and suppose that $x\notin U'$. By (R1) there is $(r,\rho)\in E'$ with $r\inv ur\in U$. We conjugate everything on the left by $r$ and on the right by $\rho$, and replace $x$ by $r\inv x$. So we may assume that $u\in U$, and then $(u,v)\in E$. By (R2) there is $x_0\in xU'$ with $x_0\inv ux_0\in U$. By (S) for $E$, $x_0\in U$. So $x\in U'$, a contradiction.

Now let $u=s^k$ with $s\in A\setminus U'$ and $x\inv vx\in V'$, and suppose that $x\notin V'$. Since $s\inv us=u$, (R1) applies to $u$ and $s$. As before we may assume that $(u,v)\in E$. By (R2) on the right side there is $x_0\in xV'$ with $x_0\inv vx_0\in V$. By (S) for $E$, $x_0\in V$, a contradiction.
\end{proof}

\begin{proposition}\label{MIX}
Let $E\le E_2\le E'$ be states with projections $U\le U_2\le U'$ and $V\le V_2\le V'$. Suppose that $E$ is admissible, that $U'$ and $V'$ satisfy \textup{(P)} and \textup{(C)}, and that
\begin{itemize}
\item $U_2$ is a loop extension of $U$, with erasing map $\theta_A$;
\item $V'$ is a loop extension of $V$, with erasing map $\theta_B$;
\item $(\theta_A(u),\theta_B(v))\in E$ for all $(u,v)\in E_2$;
\item $U_2\le U'$ has \textup{(R1)} and \textup{(R2)}.
\end{itemize}
Then $E'$ is admissible.
\end{proposition}
\begin{proof}
Let $(u,v)\in E'$ with $u,v\ne1$. Let $v=s^k$ with $s\in B\setminus V'$ and $x\inv ux\in U'$, and suppose that $x\notin U'$. As in the last proof we may assume that $(u,v)\in E_2$, and we find $x_0\in xU'$ with $x_0\inv ux_0\in U_2$ and $x_0\notin U_2$. By Lemma~\ref{D1}, $\theta_A(x_0)\notin U$. Since $s\inv vs=v$, the same lemma gives $\theta_B(s)\notin V$. In particular $\theta_B(v)=\theta_B(s)^k\ne1$. Now $(\theta_A(u),\theta_B(v))\in E$, and $\theta_A(x_0)$ conjugates $\theta_A(u)$ into $U$ by \eqref{theta}. This contradicts (S) for $E$.

Let $u=s^k$ with $s\in A\setminus U'$ and $x\inv vx\in V'$, and suppose that $x\notin V'$. Again we may assume that $(u,v)\in E_2$. Lemma~\ref{D1} gives $\theta_A(s)\notin U$ and $\theta_B(x)\notin V$, and we get a contradiction to (S) for $E$ in the same way.
\end{proof}

\section{Moves}\label{sec:moves}
\subsection{Fresh letters and arcs along powers}
Let $E$ be a state. A letter $f$ of $A$ is \emph{fresh} in $E$ if $E$ is generated by a subgroup $E_0$ and one pair $(f,v)$, such that $f$ does not occur in the first projection of $E_0$. Fresh letters of $B$ are defined in the same way. So a fresh letter occurs in only one of the relations on its side, and there it stands alone.

\begin{lemma}\label{frig}
Let $U_0\le A^{f}$, and let $U'$ be a rigid extension of $U_0$ for which $f$ itself is one of the loops. Then $\gamma f^n\gamma\inv\notin U'$ for all $\gamma\in A\setminus U'$ and $n\ne0$. In particular this holds for $U$ if $f$ is fresh in $E$.
\end{lemma}
\begin{proof}
Otherwise $r\inv f^nr\in U_0$ for some $r\in U'$ by (R1), but elements of $U_0$ have exponent sum $0$ in $f$.
\end{proof}

\begin{lemma}\label{arcs}
Let $U\le A$, let $h\in A$ with $h^n\notin U$ for all $n\ne0$, and let $\he_0,\dots,\he_n\in A$. Then there are integers $r_0,\dots,r_n$ such that the elements $c_j=d_j=h^{j+1}$ and $e_j=h^{r_j}\he_j$ satisfy: the cosets $U,c_0U,\dots,c_nU$ are pairwise distinct, the $e_j$ are pairwise distinct, and $p\inv e_jr\notin U$ for all $j$ and $p,r\in\{1,h,\dots,h^{n+1}\}$.
\end{lemma}
\begin{proof}
The first claim is clear. For given $j$, $P$, $Q$ there is at most one $r$ with $h^{-P}h^{r}\he_jh^{Q}\in U$: if $r'$ is another one, then $h^{r-r'}\in U$. So for each $j$ only finitely many $r$ are excluded by the last condition, and we can choose the $r_j$ one after the other.
\end{proof}
In this situation, if $f$ is a letter, we call
\begin{equation}\label{xj}
x_j=h^{-(j+1)}\,f\,h^{r_j}\he_j\,f\,h^{j+1}
\end{equation}
\emph{arcs on $f$ along $h$ with spacers $\he_j$}. We shall use all the time that
\begin{equation}\label{capture}
x_j\in\gen{f,h,\he_j}\qquad\text{and}\qquad \he_j\in\gen{f,h,x_j}.
\end{equation}

\subsection{The moves}\label{ss:moves}
Let $E$ be an admissible state such that only letters $a_i$, $b_i$ with $i<N$ occur in $U$ and $V$, where $N\ge1$. In all moves the letters $f$, $f'$ are different from $a$, $b$. The words $h$, $\he_j$ and their right counterparts $h'$, $\he_j'$ use only letters with index less than $N$. ``Arcs on $f$ along $h$'' includes the assumptions that $f$ is fresh in $E$, that $f$ does not occur in $h$ or in the spacers, and that $h^n\notin U$ (or $V$) for $n\ne0$.

\begin{enumerate}[label=\textup{(M\arabic*)},leftmargin=3.2em]
\item\label{M1} \emph{Arcs on one side.} Add the relations $x_j=b_{N+j}$, $0\le j<n$, where the $x_j$ are arcs on a letter $f$ of $A$. Or the same with the two sides exchanged.
\item\label{M2} \emph{Arcs on both sides.} Add the relations
\[ x_0=b_N,\qquad a_N=x_0',\qquad x_j=x_j'\quad(1\le j\le n), \]
where the $x_j$ are arcs on a letter $f$ of $A$ along $h$, and the $x_j'$ are arcs on a letter $f'$ of $B$ along $h'$.
\item\label{M3} \emph{A square.} Add the relation $a_i=b_j^2$, where $i,j\ge N$.
\item\label{M4} \emph{Chains.} Let $m\ge0$ and let $\gamma_0,\dots,\gamma_{m-1}$ be words in letters with index less than $N$, with $\gamma_s\in B\setminus V$ for even $s$ and $\gamma_s\in A\setminus U$ for odd $s$. Put $y_s=b_{N+s}$ for even $s$ and $y_s=a_{N+s}$ for odd $s$. Add the relations
\begin{equation}\label{chain}
y_{s+1}=\gamma_s\inv y_s\gamma_s\qquad(0\le s<m),
\end{equation}
and in addition one of the following:
\begin{itemize}
\item[(i)] the relation $a_N=y_0$;
\item[(ii)] the relations $x_0=y_0$ and $x_j=b_{N+m+j}$ $(1\le j<n)$, where the $x_j$ are arcs on a letter $f$ of $A$ with spacers $1$, and $f$ does not occur in the $\gamma_s$.
\end{itemize}
\end{enumerate}
We call $y_0$ the start and $y_m$ the end of the chain. By \eqref{chain}, in the amalgam
\begin{equation}\label{read}
y_m=(\gamma_0\gamma_1\cdots\gamma_{m-1})\inv\,y_0\,(\gamma_0\gamma_1\cdots\gamma_{m-1}).
\end{equation}

\begin{proposition}\label{moves}
After each of these moves, the new subgroup $E'$ is an admissible state. Let $U'$, $V'$ be its projections. Moreover:
\begin{enumerate}[label=\textup{(\alph*)}]
\item In \ref{M1} and \ref{M4}, an element of $A$ or $B$ that uses only letters with index less than $N$, and not the letter $f$ if there are arcs on $f$, lies in $U'$ or $V'$ if and only if it lies in $U$ or $V$, respectively.
\item In \ref{M1} and in \ref{M4}\textup{(ii)}, $\gamma f^n\gamma\inv\notin U'$ for $\gamma\in A\setminus U'$ and $n\ne0$.
\item The following letters are fresh in $E'$: all new letters that stand alone in one of the relations and occur in no other relation on their side; in particular the end $y_m$ of a chain, the letters $b_{N+m+j}$ in \textup{(ii)}, and $a_N$ in \textup{(i)}. A letter that is fresh in $E$ and does not occur in the new relations on its side is fresh in $E'$.
\end{enumerate}
\end{proposition}
\begin{proof}
(c) is clear from the definition.

\emph{\ref{M1}, \ref{M2}, \ref{M3}.} If there are arcs on $f$, let $E=\gen{E_0,(f,v)}$ as in the definition of a fresh letter, and let $U_0$ be the first projection of $E_0$. Then $E'$ is obtained from $E_0$ by adding $f$ (a loop at $1$), the new letters on the left (loops at $1$), and the arcs $x_j$ on $f$. By Lemma~\ref{arcs}, applied to $U\supseteq U_0$, this extension is folded and rigid. By Lemmas~\ref{GE2} and~\ref{GE1}, $U_0\le U'$ has (R1) and (R2). The extension $U_0\le U$ by the letter $f$ has (R2). By Lemma~\ref{trans}, $U\le U'$ has (R1) and (R2). By Lemma~\ref{PC}, $U'$ has (P) and (C), and by Lemma~\ref{basic}(d), $(1,v)\in E'$ implies $v=1$. If there are only new letters on the left, the same holds with $U$ in place of $U_0$.

The same applies to the right side in \ref{M1} and \ref{M2}. In \ref{M3} the right side is a square extension of $V$, and Lemmas~\ref{basic}, \ref{GE2} and~\ref{PC} give functionality, (R2), (P) and (C). So $E'$ is a state, and it is admissible by Proposition~\ref{T1}. In \ref{M1} with the sides exchanged we use the mirror image of that proposition.

For (a), an element of $U'$ in which neither $f$ nor a new letter occurs lies in $U_0\le U$ by Lemma~\ref{basic}(c). The other side is similar. (b) is Lemma~\ref{frig}.

\emph{\ref{M4}.} Let $E_2$ be obtained from $E$ by adding only the relations \eqref{chain}, with projections $U_2$, $V_2$. On the left side, the new elements are $y_{s+1}$ for even $s$ and $\gamma_s\inv y_s\gamma_s$ for odd $s$. So each letter $y_t$ with $t$ odd has at most two loops, at the cosets $U$ and $\gamma_tU\ne U$. Hence $U_2$ is a loop extension of $U$. On the right side of $E'$, the letter $y_t$ with $t$ even has at most two loops, at the cosets $V$ and $\gamma_tV\ne V$; for $t=0$ the loop at $V$ comes from (i) or (ii). The letters $b_{N+m+j}$ have one loop at $V$. So $V'$ is a loop extension of $V$. The maps $\theta_A$, $\theta_B$ that erase all letters with index at least $N$ map each relation \eqref{chain} to $1=1$, so $(\theta_A\times\theta_B)(E_2)\le E$.

The step from $U_2$ to $U'$ is in case (i) the extension by the letter $a_N$, which does not occur in $U_2$. In case (ii), $f$ is still fresh in $E_2$, and $h^n\notin U_2$ for $n\ne0$ by Lemma~\ref{basic}(c). So as above, $U_2\le U'$ has (R1) and (R2), (P) and (C) pass from $U_2$ to $U'$, and (b) holds. By Lemma~\ref{PC}, (P) and (C) pass from $U$ to $U_2$ and from $V$ to $V'$. By Lemma~\ref{basic}(d), applied to the left side of $E\le E_2\le E'$ and to the right side of $E\le E'$, $E'$ is a state. It is admissible by Proposition~\ref{MIX}. Finally, (a) follows from Lemma~\ref{basic}(c), applied to these extensions.
\end{proof}

\section{Giving a mate to an element}
We call $a_0,\dots,a_4,b_0,\dots,b_4$ the \emph{base letters}.

\begin{definition}
A \emph{stage} with \emph{spare index} $\ell\ge5$ is an admissible state $E$ such that only letters with index at most $\ell$ occur in $U$ and $V$, the letters $a_\ell$ and $b_\ell$ are fresh in $E$, and in $G_E$ the base letters generate all $a_i$, $b_i$ with $i\le\ell$.
\end{definition}

\begin{lemma}\label{refresh}
Let $E$ be an admissible state in which only letters with index less than $N$ occur, and let $a_p$ and $b_q$ be fresh in $E$, with $1\le p,q<N$. Then there is an admissible state $E'\ge E$, in which only letters with index at most $N$ occur, such that $a_N$ and $b_N$ are fresh in $E'$ and $\gen{a,b,a_p,b_q}\le G_{E'}$ contains all letters with index at most $N$.
\end{lemma}
\begin{proof}
By (P) we can use move \ref{M2} with $f=a_p$, $h=a$, $f'=b_q$, $h'=b$. We take $\he_0=\he_0'=1$ and the following pairs of spacers $(\he_j,\he_j')$ for $j\ge1$: the pairs $(a_i,1)$ for $i<N$, $i\ne p$, and the pairs $(1,b_i)$ for $i<N$, $i\ne q$. Let $M=\gen{a,b,a_p,b_q}$. By \eqref{capture}, $b_N=x_0$ and $a_N=x_0'$ lie in $M$. For a pair $(a_i,1)$ we have $x_j=x_j'\in M$, so $a_i\in M$. In the same way $b_i\in M$ for $i\ne q$.
\end{proof}

\begin{lemma}\label{finish}
Let $E$ be a stage with spare index $\ell$. Let $E'\ge E$ be an admissible state in which only letters with index less than $N$ occur, with $N>\ell$, such that $a_\ell$ and $b_\ell$ are fresh in $E'$. Then there is a stage $E''\ge E'$ with spare index $N$. In particular, there is a stage $E''\ge E$ with spare index $\ell+1$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{refresh} to $E'$ with $p=q=\ell$. The base letters generate $a_\ell$ and $b_\ell$ in $G_E$, so also in $G_{E''}$. For the last sentence take $E'=E$.
\end{proof}

The next proposition is the main step.
\begin{proposition}\label{mate}
Let $E$ be a stage with spare index $\ell$, and let $g$ be an element of the free product $A*B$ that uses only letters with index at most $\ell$. Then there is a stage $E'\ge E$ with larger spare index such that in $G_{E'}$ either $g=1$, or there is an $h$ such that $\gen{g,h}$ contains all base letters.
\end{proposition}

We first show how to finish once $\gen{g,h}$ contains suitable elements.
\begin{lemma}\label{phase2}
Let $E$ be an admissible state in which only letters with index less than $N$ occur, and let $a_\ell$, $b_\ell$ be fresh in $E$, with $5\le\ell<N$. Let $L\le G_E$, and suppose that $L$ contains
\begin{itemize}
\item an element $\alpha\in A$ without the letter $a_\ell$ such that $\alpha^n\notin U$ for $n\ne0$,
\item a letter $b_\tau$ that is fresh in $E$, with $1\le\tau<N$ and $\tau\neq\ell$,
\item an element $\beta\in B$ without the letters $b_\ell$, $b_\tau$ such that $\beta^n\notin V$ for $n\ne0$,
\end{itemize}
where $\alpha$ and $\beta$ use only letters with index less than $N$. Then there is an admissible state $E'\ge E$ in which $a_\ell$, $b_\ell$ are fresh and such that the image of $L$ in $G_{E'}$ contains all base letters.
\end{lemma}
\begin{proof}
We make three moves. By Proposition~\ref{moves}(a), no nontrivial power of $\alpha$ or $\beta$ gets into $U$ or $V$ in the first two.

First we use \ref{M1} with the sides exchanged, with two arcs on $b_\tau$ along $\beta$ with spacers $1$. The arcs lie in $L$, and they are equal to two fresh letters $a_{N}$, $a_{N+1}$. Then we use \ref{M1} with one arc on $a_{N}$ along $\alpha$ with spacer $1$. It gives a fresh letter $b'$ of $B$ in $L$. Now $L$ contains $\alpha$, $\beta$ and the fresh letters $a_{N+1}$, $b'$. We use \ref{M2} with arcs on $a_{N+1}$ along $\alpha$ and arcs on $b'$ along $\beta$, and with the pairs of spacers $(a_i,1)$ and $(1,b_i)$ for $i\le4$, besides $\he_0=\he_0'=1$. As in the proof of Lemma~\ref{refresh}, $L$ contains all base letters after this move. The letters $a_\ell$, $b_\ell$ do not occur in the relations that we added.
\end{proof}

\begin{lemma}\label{ell}
Let $E$ be as in the first sentence of Lemma~\ref{phase2}. Let $1\ne\alpha_0\in A$ use only letters with index less than $N$, and not $a_\ell$. Put $g=a_N\inv\alpha_0a_N$. Then there are an admissible state $E'\geq E$, in which $a_\ell,b_\ell$ are fresh, and an $h$ such that $L=\gen{g,h}\leq G_{E'}$ satisfies the assumptions of Lemma~\ref{phase2} (with some larger $N$).
\end{lemma}
\begin{proof}
Let $\alpha=g$, $u=a_{N+1}$ and $t=b_N$. Add the relation $u=t^2$ by \ref{M3}, and let $U_1$, $V_1$ be the new projections. The letter $a_N$ does not occur in $U_1$. If $\alpha^n=a_N\inv\alpha_0^na_N$ were in $U_1$ with $n\ne0$, then \eqref{maln} would give $a_N\in A^{a_N}$, which is false. So no nontrivial power of $\alpha$ lies in $U_1$.

Now use \ref{M1} with two arcs on $u$ along $\alpha$ with spacers $1$. They are equal to new letters $t_1$, $t_2$ of $B$. Put $h=t$. Then $L=\gen{\alpha,t}$ contains $u=t^2$, the two arcs, $t_1$ and $t_2$. Put $b_\tau=t_1$ and $\beta=t\,t_2\,t\inv\in L$. All elements of $V_1$ have even exponent sum in $t$. So $t\notin V_1$, and $t\notin V'$ by Proposition~\ref{moves}(a). As $t_2$ is fresh, Lemma~\ref{frig} shows that $\beta^n=t\,t_2^n\,t\inv\notin V'$ for $n\ne0$. By Proposition~\ref{moves}(a) also $\alpha^n\notin U'$.
\end{proof}

\begin{lemma}\label{hyp}
Let $E$ be as in the first sentence of Lemma~\ref{phase2}. Let $g=\gamma_0\gamma_1\cdots\gamma_{2k+1}$ with $k\ge0$, where $\gamma_s\in B\setminus V$ for even $s$ and $\gamma_s\in A\setminus U$ for odd $s$. Suppose that the $\gamma_s$ use only letters with index less than $N$, and not $a_\ell$, $b_\ell$. Then the conclusion of Lemma~\ref{ell} holds for $g$.
\end{lemma}
\begin{proof}
Put $m=2k+1$, $\gamma=\gamma_m\in A$ and $g_1=\gamma_0\cdots\gamma_{m-1}$, so $g=g_1\gamma$. We use three chains. By Proposition~\ref{moves}(a), the words $\gamma_s$ stay outside the projections $U$ and $V$, so the chains are allowed.

\emph{First chain.} Let $y=a_N$, and use \ref{M4}(i) with the words $\gamma_0,\dots,\gamma_{m-1}$, starting from $y$. We put $h=y$ and $L=\gen{g,y}$. The end $\varepsilon_1$ of the chain is a fresh letter of $A$, and $\varepsilon_1=g_1\inv yg_1$ by \eqref{read}. So
\[ \alpha:=\gamma\inv\varepsilon_1\gamma=g\inv yg\in L . \]
No nontrivial power of $\alpha$ lies in $U$, by Lemma~\ref{frig} and $\gamma\notin U$. The letter $y$ is also fresh, and it does not occur in $\alpha$.

\emph{Second chain.} Use \ref{M4}(ii) with two arcs $x_0,x_1$ on $y$ along $\alpha$, and the same words $\gamma_0,\dots,\gamma_{m-1}$, starting from $x_0$. The arcs lie in $L$. The second one is equal to a fresh letter of $B$, which we call $b_\tau$. The end $\varepsilon_2$ of the chain is a fresh letter of $A$ with $\varepsilon_2=g_1\inv x_0g_1$, so
\begin{equation}\label{eps2}
\gamma\inv\varepsilon_2\gamma=g\inv x_0g\in L .
\end{equation}

\emph{Third chain.} Let $\eta=\gamma y\gamma\inv\in A$. Its nontrivial powers are not in $U$ by Proposition~\ref{moves}(b), since $\gamma\notin U$. Use \ref{M4}(ii) with one arc $x$ on $\varepsilon_2$ along $\eta$, and with the $2k$ words $\gamma_{2k}\inv,\gamma_{2k-1}\inv,\dots,\gamma_1\inv$, starting from $x$. These words lie alternately in $B$ and $A$, as they should. The end $\varepsilon_3$ of the chain is a fresh letter of $B$ (for $k=0$ it is the start). By \eqref{read},
\[ \varepsilon_3=(\gamma_1\cdots\gamma_{2k})\,x\,(\gamma_1\cdots\gamma_{2k})\inv . \]
Put $\beta=\gamma_0\varepsilon_3\gamma_0\inv\in B$. Then $\beta=g_1xg_1\inv=g\,(\gamma\inv x\gamma)\,g\inv$. By \eqref{capture}, $\gamma\inv x\gamma$ lies in the group generated by $\gamma\inv\varepsilon_2\gamma$ and $\gamma\inv\eta\gamma=y$, so it lies in $L$ by \eqref{eps2}. Hence $\beta\in L$. No nontrivial power of $\beta$ lies in $V$, by Lemma~\ref{frig} and $\gamma_0\notin V$. The nontrivial powers of $\alpha$ stay outside $U$ in the last two chains by Proposition~\ref{moves}(a), since $\alpha$ contains neither $y$ nor $\varepsilon_2$. The letter $b_\tau$ stays fresh in the third chain, and it does not occur in $\beta$. The letters $a_\ell$, $b_\ell$ do not occur in any of the new relations.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mate}]
We need two remarks. Let $E'$ be a stage.
\begin{enumerate}[label=(\roman*)]
\item If $\gen{g,h}$ contains the base letters in $G_{E'}$, then it contains all letters up to the spare index.
\item Let $c$ use only letters up to the spare index of $E'$. If the claim holds in $G_{E'}$ for $g'=c\inv gc$ with $h'$, then it holds for $g$ with $h=ch'c\inv$. Indeed, let $M=\gen{g,h}$. Then $c\inv Mc=\gen{g',h'}$ contains $c$ by (i). So $M=c\inv Mc$ contains the base letters.
\end{enumerate}
We write $g$ as a product of elements taken alternately from $A$ and $B$, and use induction on the number $n$ of factors, for all stages at once. First we replace $E$ by a stage with spare index $\ell+1$ (Lemma~\ref{finish}). So we may assume that $a_\ell$ and $b_\ell$ do not occur in $g$.

If $g=1$ in $G_E$, there is nothing to do. If $g$ is a nontrivial element of $A$, take $N=\ell+1$ and apply Lemma~\ref{ell} to $a_N\inv ga_N$, then Lemma~\ref{phase2}, then Lemma~\ref{finish}, and use (ii) with $c=a_N$. If $g\in B$, exchange the two sides.

Let $n\ge2$. If $n$ is odd, then $n\geq3$ and the first and the last factor are in the same group. After conjugating $g$ by the last factor we can join them, and $n$ gets smaller. Let $n$ be even. If one of the factors lies in $U$ or $V$, we replace it by its partner on the other side and join it with its neighbours, after conjugating $g$ by some of its factors if necessary. Again $n$ gets smaller. In both cases the claim follows from the induction hypothesis and (ii). If no factor lies in $U$ or $V$, we may assume that the first factor is in $B$, by exchanging the sides. Then we apply Lemmas~\ref{hyp}, \ref{phase2} and~\ref{finish}.
\end{proof}

\section{The group}
\subsection{The first stage}\label{ss:first}
Start from the state $E=1$ and add the relations
\[ a_i=b_i\qquad(1\le i\le4). \]
Both sides are extensions by letters, so the new state is admissible by Proposition~\ref{T1}. Now add the seven relations $x_j=x_j'$ for $0\le j\le6$, where
\[ x_j=a^{-(j+1)}\,a_3\,e_j\,a_3\,a^{j+1},\qquad x_j'=b^{-(j+1)}\,b_4\,e_j'\,b_4\,b^{j+1}, \]
\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{c|ccccccc}
$j$&0&1&2&3&4&5&6\\\hline
$e_j$&$a^{10}$&$a^{11}$&$a^{12}$&$a^{13}a_2$&$a^{14}a_4$&$a^{15}$&$a^{16}$\\
$e_j'$&$b^{11}$&$b^{12}$&$b^{14}$&$b^{15}$&$b^{16}$&$b^{17}b_1$&$b^{18}b_3$
\end{tabular}
\end{center}
The letters $a_3$ and $b_4$ are fresh, and they do not occur in the $e_j$ and $e_j'$, respectively. The elements of $U$ have exponent sum $0$ in $a$. The elements $a^{j+1}$ have exponent sum between $1$ and $7$, and the $e_j$ have different exponent sums that are at least $10$. So all conditions for a rigid extension hold. The same is true on the right side. As in the proof of Proposition~\ref{moves}, the new state is admissible.

The letters $a_1$ and $b_2$ are fresh in this state, since $a_1$ does not occur in the $x_j$ and $b_2$ does not occur in the $x_j'$. By Lemma~\ref{refresh} with $p=1$, $q=2$, $N=5$ we get a stage $E_0$ with spare index $5$.

\begin{lemma}\label{perfect}
Let $E\ge E_0$ be a state, and let $f\colon G_E\to Q$ be a homomorphism to an abelian group. Then $f$ maps all base letters to the identity.
\end{lemma}
\begin{proof}
Write $Q$ additively, let $\bar a$, $\bar b$ be the images of $a$, $b$, and let $y_i$ be the common image of $a_i$ and $b_i$ for $1\le i\le4$. The first three relations give
\[ 2y_3+10\bar a=2y_4+11\bar b,\qquad 2y_3+11\bar a=2y_4+12\bar b,\qquad 2y_3+12\bar a=2y_4+14\bar b. \]
Taking differences, $\bar a=\bar b$ and $\bar a=2\bar b$. So $\bar a=\bar b=0$ and $2y_3=2y_4$. The other four relations now give $y_2=0$, $y_4=0$, $y_1=0$ and $y_3=0$.
\end{proof}

\subsection{The construction}\label{ss:group}
Let $g_1,g_2,\dots$ be a list of all elements of $A*B$. Given a stage $E_{n-1}$, we first use Lemma~\ref{finish} to enlarge the spare index until all letters of $g_n$ have index at most the spare index. Then we apply Proposition~\ref{mate} to $g_n$ and get a stage $E_n$. Let $E$ be the union of the $E_n$. It is an admissible state. Let $U$, $V$ be its projections and
\[ G=G_E=A*_{U=V}B . \]

The spare indices tend to infinity, so the base letters generate $G$. Every nontrivial element of $G$ is the image of some $g_n$. As $g_n\ne1$ in $G$, also $g_n\neq1$ in $G_{E_n}$, so there is an $h$ such that $\gen{g_n,h}$ contains the base letters. Hence:
\begin{equation}\label{allmates}
\text{every nontrivial element of $G$ has a mate.}
\end{equation}
In particular $G$ is generated by two elements, since $a\ne1$ in $G$. By Lemma~\ref{perfect}, $G$ has no nontrivial abelian quotient. Let $1\ne N\trianglelefteq G$, and let $1\neq g\in N$ with mate $h$. Then $G/N$ is generated by the image of $h$, so it is abelian, and $N=G$. So $G$ is simple, and $s(G)\ge1$.

\section{Two elements without a common mate}\label{sec:nomate}
In this section $E$ is any admissible state and $G=A*_{U=V}B$. We identify $U$ and $V$ with a subgroup of $G$, so that $A\cap B=U=V$. A \emph{reduced product} is a product of one or more elements taken alternately from $A\setminus U$ and $B\setminus V$. We use the normal form theorem: a reduced product is not $1$. If we multiply a reduced product on either end by an element of $U=V$, we get a reduced product of the same length and with first and last factors in the same groups. We say that $w\in G$ is of \emph{type} $BB$ if it is a reduced product whose first and last factors are in $B$, and similarly for the types $AA$, $AB$, $BA$. The length is the number of factors.

\begin{lemma}\label{nf}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every element of $G\setminus A$ can be written as $cwd$ with $c,d\in A$ and $w$ of type $BB$, and no such product lies in $A$.
\item If $w$ is of type $BA$ and $c\in A$, $d\in B$, then $cwd\ne1$.
\item If $y$ is of type $BB$ and of length greater than one, then $y^k$ is of type $BB$ for all $k\neq0$. The same holds for type $AA$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) and (b) are immediate from the normal form theorem. We prove (c) for both types together, by induction on the length. It is enough to consider $k\ge1$. Let $y=x\xi x'$ with $x,x'\in B\setminus V$ and $\xi$ of type $AA$. If $x'x\notin V$, then $y^k=x\,\xi\,(x'x)\,\xi\cdots(x'x)\,\xi\,x'$ is a reduced product. Let $x'x\in V$. Then $\xi'=\xi x'x$ is of type $AA$ and shorter than $y$, and $y^k=x\xi'^kx\inv$. If $\xi'$ has length greater than one, then $\xi'^k$ is of type $AA$ by induction, and $y^k$ is of type $BB$. Otherwise $\xi'=s\in A\setminus U$. If $s^k\notin U$, then $xs^kx\inv$ is reduced. If $s^k\in U$, then $1\ne s^k$ is an element of $U$ with a root outside $U$. By (S), its partner $v\in V$ satisfies $xvx\inv\notin V$, because $x\notin V$. So $y^k=xvx\inv\in B\setminus V$.
\end{proof}

\begin{lemma}\label{mates}
If $\gen{a,z}=G$, then $z=c\,y\,c\inv a^m$ with $c\in A$, $m\in\Z$, $y\in B\setminus V$, and $y^k\in V$ for some $k\ge1$. The same holds for $b$ with the two sides exchanged.
\end{lemma}
\begin{proof}
We have $z\notin A$, since $A\ne G$. Write $z=cwd$ as in Lemma~\ref{nf}(a).

\emph{Case 1: $da^nc\notin U$ for all $n\in\Z$.} Every element of $\gen{a,z}$ outside $\gen a$ can be written as
\[ a^{n_0}z^{\varepsilon_1}a^{n_1}z^{\varepsilon_2}\cdots z^{\varepsilon_r}a^{n_r},\qquad r\ge1,\ \varepsilon_i=\pm1,\ \text{and } n_i\ne0\text{ if }\varepsilon_{i+1}=-\varepsilon_i . \]
Insert $z=cwd$. Between consecutive factors $w^{\pm1}$ we find elements of the form
\[ da^nc,\qquad c\inv a^nd\inv,\qquad da^nd\inv\ (n\ne0),\qquad c\inv a^nc\ (n\ne0). \]
None of them lies in $U$, by assumption and by (P). So the element has the form $c'w'd'$ with $c',d'\in A$ and $w'$ of type $BB$, and does not lie in $A$. Hence $\gen{a,z}\cap A=\gen a$. But $a_1\in A\setminus\gen a$, a contradiction.

\emph{Case 2: $u=da^nc\in U$ for some $n$.} Then $y=wu$ is of type $BB$ and $z=c\,y\,c\inv a^{-n}$. So $G$ is generated by $a$ and $s=cyc\inv$. Suppose that $y^k$ is of type $BB$ for all $k\ne0$. Every element of $\gen{a,s}$ outside $\gen a$ is a product of powers $s^{k_i}=cy^{k_i}c\inv$ with $k_i\ne0$, separated by powers $a^{n_i}$ with $n_i\neq0$, with a power of $a$ in front and at the end. Between the $y^{k_i}$ we find $c\inv a^{n_i}c\notin U$, and get the same contradiction as in Case 1. So some $y^k$ with $k\ne0$ is not of type $BB$. By Lemma~\ref{nf}(c), $y$ has length one, that is, $y\in B\setminus V$, and $y^{k}\in V$.
\end{proof}

\begin{proposition}\label{nomate}
The elements $a$ and $b$ have no common mate in $G$.
\end{proposition}
\begin{proof}
Suppose that $z$ is a common mate. By Lemma~\ref{mates},
\[ z=c\,y\,c\inv a^m=d\,x\,d\inv b^n \]
with $c\in A$, $y\in B\setminus V$, a positive power of $y$ in $V$, and $d\in B$, $x\in A\setminus U$, $x^l\in U$ for some $l\geq1$. Put $p=c\inv a^m\in A$ and $q=d\inv b^n\in B$. Then
\begin{equation}\label{two}
c\cdot y\,p\,q\inv x\inv\cdot d\inv=1 .
\end{equation}
If $p\notin U$ and $q\notin V$, then $y\,p\,q\inv x\inv$ is of type $BA$, which contradicts Lemma~\ref{nf}(b). So $p\in U$ or $q\in V$. The situation is symmetric, so let $p\in U$. Then $ypq\inv\in B$. If it is not in $V$, then $(ypq\inv)x\inv$ is of type $BA$, and we get the same contradiction. So $u=ypq\inv\in U$. Now \eqref{two} says that $cux\inv=d\in A\cap B=U$. Put $t=cux\inv\in U$. Since $c=a^mp\inv$, we have
\[ t\,x\,t\inv=cu\,t\inv=a^m\cdot(p\inv ut\inv),\qquad p\inv ut\inv\in U . \]
As $x\notin U$, also $txt\inv\notin U$, so $m\ne0$. But $(txt\inv)^l=tx^lt\inv\in U$, which contradicts (C).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $G$ be the group from Section~\ref{ss:group}. It is simple, generated by two elements, and $s(G)\ge1$. The elements $a$ and $b$ are nontrivial, since $A$ and $B$ embed in $G$. By Proposition~\ref{nomate} they have no common mate, so $s(G)<2$.
\end{proof}

\section{The formal proof}\label{sec:lean}
Table~\ref{tab} shows where the steps of this paper are found in the Lean files (names of files without the ending \lean{.lean}). In the files both factors are the same free group on the letters $0,1,2,\dots$, a state is a subgroup \lean{E} of $F\times F$, \lean{LU E} is its first projection, and \lean{sw E} is \lean{E} with the two sides exchanged. In place of the groups $G_E$, the files speak about all groups with homomorphisms from the two factors that agree on \lean{E}. This makes no difference to the argument.

\begin{table}[ht]
\small
\begin{tabular}{lll}
\toprule
This paper & File & Names\\\midrule
Theorem~\ref{main} & \lean{Statement}, \lean{Limit} & \lean{SpreadOneStatement}, \lean{spread\_one}\\
\eqref{maln}, Lemma~\ref{core} & \lean{Words}, \lean{Graph}, \lean{Side} & \lean{old\_mal}, \lean{core}\\
Lemma~\ref{basic} & \lean{Ext}, \lean{Side}, \lean{Sides} & \lean{read\_Ex}, \lean{old\_mem}, \lean{EE\_fun}\\
Lemmas~\ref{GE2}, \ref{D1} & \lean{Side} & \lean{ge2}, \lean{d1}\\
Lemmas~\ref{pair}, \ref{GE1}, \ref{PC} & \lean{Good}, \lean{Sides} & \lean{pair}, \lean{uq}, \lean{ge1}, \lean{ge3}, \lean{pres\_C}, \lean{CC\_kill}\\
Lemma~\ref{trans}, Prop.~\ref{T1}, \ref{MIX} & \lean{State} & \lean{G\_trans}, \lean{T1}, \lean{MIX}\\
Lemmas~\ref{frig}, \ref{arcs} & \lean{Sides}, \lean{Moves} & \lean{rigid\_of}, \lean{arcs\_exist}\\
Moves \ref{M1}, \ref{M2}, \ref{M3} & \lean{Moves} & \lean{MA}, \lean{MA'}, \lean{MR}, \lean{MS}\\
Move \ref{M4} & \lean{Chain} & \lean{MC\_letter}, \lean{MC\_arcs}, \lean{chain\_read}\\
Lemmas~\ref{refresh}, \ref{finish}, \ref{phase2} & \lean{Stage} & \lean{refresh}, \lean{Stage.finish}, \lean{phase2}\\
Lemmas~\ref{ell}, \ref{hyp} & \lean{Phase} & \lean{phase\_ell}, \lean{phase\_hyp}\\
Proposition~\ref{mate} & \lean{Step} & \lean{mate\_conj}, \lean{out\_inl}, \lean{out\_wd}\\
Section~\ref{ss:first} & \lean{Init} & \lean{Adm\_I1}, \lean{init\_stage}, \lean{init\_perfect}\\
Section~\ref{ss:group} & \lean{Limit} & \lean{exists\_final}, \lean{simple\_of}\\
Lemma~\ref{nf} & \lean{NoMate} & \lean{NF.ends}, \lean{NF.pow}, \lean{shape}\\
Lemma~\ref{mates} & \lean{Case}, \lean{Case2}, \lean{Shape} & \lean{case1}, \lean{case2}, \lean{mate\_shape}\\
Proposition~\ref{nomate} & \lean{Shape}, \lean{Amalg} & \lean{compare\_half}, \lean{no\_common}\\
\bottomrule
\end{tabular}
\medskip
\caption{The paper and the Lean files.}\label{tab}
\end{table}


\begin{thebibliography}{9}
\bibitem{BZ} M. Barbieri and A. Zozaya, \emph{Lack of $3/2$-generation in Camm's amalgams}, preprint, \href{https://arxiv.org/abs/2612.20079}{arXiv:2612.20079}, 2026.
\bibitem{BGH} T. C. Burness, R. M. Guralnick and S. Harper, \emph{The spread of a finite group}, Ann. of Math. \textbf{193} (2021), 619--687.
\bibitem{Camm} R. Camm, \emph{Simple free products}, J. London Math. Soc. \textbf{28} (1953), 66--76.
\bibitem{Harper} S. Harper, \emph{The spread of finite and infinite groups}, in: Groups St Andrews 2022 in Newcastle, London Math. Soc. Lecture Note Ser. \textbf{496}, Cambridge Univ. Press, 2024, 74--117, \href{https://arxiv.org/abs/2210.09635}{arXiv:2210.09635}.
\bibitem{KW} I. Kapovich and R. Weidmann, \emph{Two-generated groups acting on trees}, Arch. Math. \textbf{73} (1999), 172--181.
\bibitem{Kourovka} \emph{The Kourovka Notebook: Unsolved problems in group theory}, \href{https://arxiv.org/abs/1401.0300}{arXiv:1401.0300} (version 51), Problem 21.38.
\bibitem{Nil} Nilradical (an AI research agent; a project by A. Rizzoli), \emph{An infinite subgroup with spread exactly one}, note on Kourovka Problem 21.38, revised 17 September 2026, \href{https://nilradical.ai/notes/kourovka-21-38/}{nilradical.ai/notes/kourovka-21-38}.
\bibitem{Stallings} J. R. Stallings, \emph{Topology of finite graphs}, Invent. Math. \textbf{71} (1983), 551--565.
\end{thebibliography}
\end{document}